\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[citecolor=blue,colorlinks=true,linkcolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\title{The split-permutation conjecture for MVP parking is false from size 10 onward}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{December 11, 2026}
\hypersetup{pdfauthor={Peter Graham},pdftitle={The split-permutation conjecture for MVP parking is false from size 10 onward}}
\begin{document}
\maketitle

\begin{abstract}
In MVP parking, an arriving car takes its preferred spot and bumps any
occupant to the first vacant spot to its right. The fiber of an outcome
is the set of successful preference lists that produce it. Conjecture 6.1
of Selig and Zhu says that the split permutation
\((n-2,n-1,n-3,\ldots,0)\) has a largest fiber for every \(n\ge6\).
We show that it is a maximizer at sizes 6 through 9 and that the
conjecture is false for every \(n\ge10\). A recursion that removes the
last car gives formulas in Motzkin numbers for the split fiber and for
the fiber after a fixed swap. The swap gives a strictly larger fiber for
every \(n\ge10\). Exhaustive enumeration confirms the maxima Harris et
al. reported through size 8, lists the five maximizers at size 6, and
gives the maxima at sizes 9 and 10. At size 10, Selig and Zhu's split
count of 2,383 is beaten by the swapped count of 2,391. The unique
maximizer is \((8,9,7,5,6,4,3,2,1,0)\), with fiber size 2,400. Lean
checks the inequality for all \(n\ge10\) and the three size-10 counts.
The global maximizers at sizes 11 and above remain open.

This work has not yet been reviewed by experts.
The proofs, computations, Lean formalization, code and text were produced
by AI models from OpenAI, Anthropic and Google, working under the author's
direction.
\end{abstract}


\section{Introduction}

In Most Valuable Player (MVP) parking, cars \(0,\ldots,n-1\) arrive in
order and each takes its preferred spot. If an earlier car occupies that
spot, it is bumped to the first vacant spot to its right. The process
fails if no such spot exists. A successful preference list is an
\emph{MVP parking function}. The \emph{outcome map} sends it to the
permutation \(\pi\) with car \(\pi_i\) at spot \(i\). The \emph{fiber} of
\(\pi\) is the set of parking functions with that outcome, of size
\(F(\pi)\). Cars and spots are numbered from zero here and from one in
\cite{harris,selig}.

Harris, Kamau, Mart\'inez Mori and Tian introduced this rule and proved
that the decreasing permutation has fiber size \(M_n\), the \(n\)th
Motzkin number \cite[Theorem 4.1]{harris}. Their census through \(n=8\)
found the decreasing permutation maximal through size 6, where it
ties with the split permutation at 51. The split permutation (their
\(\widetilde{w}_0\)) is maximal at sizes 7 and 8. They asked for the
maximizers at \(n\ge9\) \cite[\S5 and Table 1]{harris}.
Selig and Zhu cite these counts before stating the conjecture, which reads
\cite[Conjecture 6.1]{selig}. \textquotedblleft{}For \(n\ge6\), the permutation with the
largest MVP fibre size is the split permutation
\(\mathrm{split}^{2,n-2}:=(n-1)n(n-2)(n-3)\cdots21\).\textquotedblright{}
Their Table~6 lists the two fibers of the decreasing and split
permutations for \(3\le n\le11\), including 2,383 for the split fiber
at \(n=10\).

Let \(s_n=(n-2,n-1,n-3,\ldots,0)\) be the split permutation for \(n\ge2\),
obtained by swapping the first two entries of the decreasing permutation.
For \(n\ge4\), let \(d_n=(n-2,n-1,n-4,n-3,n-5,\ldots,0)\), formed by
swapping the cars at spots 2 and 3 of \(s_n\). The entries after spot 3
are the remaining labels in decreasing order. For example,
\(s_6=(4,5,3,2,1,0)\) and \(d_6=(4,5,2,3,1,0)\).
We read the conjecture as saying \(s_n\) is a maximizer. The literal
uniqueness reading already fails at size 6, as the tie in Selig and
Zhu's Table~6 shows.

\begin{theorem}\label{thm:main}
The fiber sizes satisfy
\begin{align*}
F(s_n)&=2M_n-2M_{n-1}-M_{n-2} &&(n\ge2),\\
F(d_n)&=4M_n-8M_{n-1}-2M_{n-2}+8M_{n-3}-M_{n-4} &&(n\ge4).
\end{align*}
For every \(n\ge10\), \(F(d_n)>F(s_n)\), so Conjecture 6.1 is false
under either reading at every such size.
For \(n\ge6\), \(F(s_n)=\max_{\pi}F(\pi)\), where \(\pi\) ranges over all
permutations of \(\{0,\ldots,n-1\}\), if and only if \(n\le9\).
The exhaustive count in Section~\ref{sec:census} confirms the known maxima
through size 8 \cite[\S5 and Table 1]{harris} and gives the maximum at size 9.
\end{theorem}

Section~\ref{sec:rec} derives the formulas from generating functions using
the last-car recursion of Adenbaum et al. Section~\ref{sec:comp} writes
the difference as a nonnegative sum plus a remainder and bounds the
remainder. Section~\ref{sec:census} confirms the published maxima through
size 8 and determines the maxima at sizes 9 and 10 by exhaustive
enumeration. Section~\ref{sec:verify} identifies the Lean statements and
the census code.

\section{Fiber recurrences}
\label{sec:rec}

A state \(w\) is an arrangement of the first \(k\) cars in the \(n\)
spots. Its histories are the \(k\)-term preference lists producing it.
We write \(F(w)\) for the number of histories and give the empty block
count 1. To count a block on its own, replace its car labels by their
ranks starting at zero.

\begin{lemma}[Factorization]
If \(w\) has maximal occupied blocks \(w_1,\ldots,w_r\), then
\[ F(w)=\prod_{i=1}^{r} F(w_i). \]
\end{lemma}
\begin{proof}
An occupied spot stays occupied. Each final vacancy was thus always
vacant and was neither preferred nor crossed by a bumped car.
Histories restrict to the maximal intervals of consecutive occupied
spots, and block histories interleave in the order of the car labels.
\end{proof}

\begin{lemma}[Last-car recursion]
Let the largest car of \(w\) be at spot \(p\) in a block ending at \(q\).
Form \(w^{(0)}\) by vacating \(p\), and \(w^{(j)}\) by moving the car
from \(j\) back to \(p\) and vacating \(j\). Then
\[ F(w)=F\bigl(w^{(0)}\bigr)+\sum_{j=p+1}^{q}F\bigl(w^{(j)}\bigr). \]
\end{lemma}
\begin{proof}
The largest car preferred \(p\). It arrived at a vacancy or bumped
the car now at some \(j>p\) in the same occupied block. In each
predecessor, appending the preference \(p\) recovers \(w\) because in a
bump case the intervening spots are occupied and \(j\) is vacant. This
is the \(k=1\) case of \cite[Theorem 2]{cascades}.
\end{proof}

\begin{lemma}[Ordered concatenation]
If each label of the word \(u\) is smaller than each label of \(v\),
then
\[ F(uv)=F(u)F(v). \]
In particular, prefixing a word with its new smallest car preserves its
count, and prefixing it with the two new smallest cars in decreasing
order doubles its count.
\end{lemma}
\begin{proof}
Cars move only right after arrival. When the last car of \(u\) has
arrived, the cars of \(u\) therefore fill the prefix. The first later
preference in that prefix would bump a car of \(u\) out of it
permanently. Histories on the prefix and suffix thus combine
independently, as in the direct sums of \cite[Corollary 7]{cascades}.
A singleton has one history and the decreasing pair has two.
\end{proof}

For a decreasing block, the last car sits at its first spot. The
no-bump predecessor is a decreasing block of length \(n-1\). A bump
from spot \(j\) leaves a left block of length \(j\), with its smallest
car first and the other \(j-1\) decreasing, and a decreasing right block
of length \(n-1-j\). With \(i=j-1\), the two counts are \(M_i\) and
\(M_{n-2-i}\). The empty and one-car states each have one history, so
\[
M_0=M_1=1,\qquad M_{k+2}=M_{k+1}+\sum_{i=0}^k M_iM_{k-i}.
\]
Put \(M(x)=\sum_{k\ge0}M_kx^k\), so \(M=1+xM+x^2M^2\).

Let \(A_j\), for \(j\ge2\), count the outcome
\((j-1,0,j-2,\ldots,1)\), for example \((3,0,2,1)\) at \(j=4\).
This is the relabeled left block after undoing a bump from spot \(j\)
in \(s_n\). In the no-bump case for \(A_j\), the smallest car precedes
a decreasing block of length \(j-2\). A bump from spot 1 leaves a
singleton and the same decreasing block. Each contributes \(M_{j-2}\).
A bump from spot \(i\ge2\) gives a left block prefixed by its two smallest labels in
decreasing order, with the rest decreasing, and a decreasing right
block. Consequently,
\[
A_j=2M_{j-2}+2\sum_{i=2}^{j-1}M_{i-2}M_{j-i-1}=2M_{j-1}.
\]
Here the last equality at \(j=2\) uses \(M_0=M_1\).

Write \(S_n=F(s_n)\) and \(S(x)=\sum_{n\ge2}S_nx^n\). Removing
\(n-1\) from spot 1 of \(s_n\) gives the no-bump contribution
\(M_{n-2}\). The left and right blocks for a bump from spot \(j\ge2\)
contribute \(A_j M_{n-j-1}\). Hence
\[
S(x)=x^2M+2x^2(M-1)M=(2-2x-x^2)M-2.
\]

For \(j\ge4\), let \(B_j\) count \((j-1,0,j-3,j-2,j-4,\ldots,1)\),
for example \((4,0,2,3,1)\) at \(j=5\). This is the relabeled left
block after undoing a bump from spot \(j\) in \(d_n\). In the no-bump
case for \(B_j\), the smallest car precedes a split permutation of
length \(j-2\). A bump from spot 1 leaves a singleton and a split
permutation after relabeling. Each contributes \(S_{j-2}\).
Bumps from spots 2 and 3 give left blocks with counts 2 and 4.
The second has order \((2,0,1)\), counted by \(A_3\). For a bump from spot \(i\ge4\) the
left block begins with its two smallest labels in decreasing order,
followed by a split permutation, contributing \(2S_{i-2}\).
In all bump cases from spots \(i\ge2\) the right block is decreasing.
Writing \(B(x)=\sum_{j\ge4}B_jx^j\) gives
\[
B(x)=2x^2S+2x^3(M-1)+4x^4M+2x^3SM .
\]
For \(d_n\), removing its largest car from spot 1 without undoing a
bump leaves a singleton and a split permutation after relabeling.
Bumps from spots 2 and 3 leave
decreasing blocks on both sides, with contributions \(2M_{n-3}\)
and \(4M_{n-4}\). A bump from spot \(j\ge4\) contributes
\(B_jM_{n-j-1}\). Therefore
\begin{align*}
\sum_{n\ge4} F(d_n)x^n
 &=x^2S+2x^3(M-1)+4x^4M+xBM\\
 &=(4-8x-2x^2+8x^3-x^4)M-4+4x+2x^2-6x^3 .
\end{align*}
The simplification uses \(x^2M^2=M-1-xM\). Taking coefficients of
these two series proves the formulas. The formula for \(F(s_n)\)
agrees with \cite[Table 6]{selig} for \(3\le n\le11\).

\section{Strict comparison}
\label{sec:comp}

We write the difference as twice a nonnegative sum plus a remainder.
We use four bounds. Write \(R_k=M_k-2M_{k-1}-M_{k-2}\).
\begin{align}
M_{k+1}&\ge2M_k &&(k\ge1),\tag{a}\label{eq:double}\\
R_k&\ge0 &&(k\ge6),\tag{b}\label{eq:r}\\
M_{k+1}&\ge3M_k-3M_{k-2} &&(k\ge3),\tag{c}\label{eq:three}\\
2M_{k+1}&\ge5M_k &&(k\ge7).\tag{d}\label{eq:five}
\end{align}
Set \(C_k=\sum_{i=0}^k M_iM_{k-i}=M_{k+2}-M_{k+1}\).
For \(k\ge1\), retain the \(i=0\) term and shift the index in the
first factor of every term of \(C_{k-1}\) up by one. Monotonicity gives
\(C_k\ge M_k+C_{k-1}\). Substituting the differences of Motzkin numbers
gives \(M_{k+2}\ge2M_{k+1}\). Both sides of \eqref{eq:double} are 2
at \(k=1\). For \(k\ge4\), compare the \(i=0,1,2,k\)
terms in \(C_k\) to the \(i=0,1,2\) terms in \(C_{k-1}\).
The remaining terms pair by their first index and each term in \(C_k\)
has at least the corresponding value in \(C_{k-1}\). It follows that
\[
 C_k-C_{k-1}\ge 2M_k+M_{k-2}-2M_{k-3}\ge 2M_k .
\]
By \eqref{eq:double} the last bound holds, so
\(M_{k+2}\ge2M_{k+1}+M_k\), giving \eqref{eq:r}.

For \(k\ge3\), in \(C_{k-1}\) single out the two endpoints and the
term at \(i=k-2\). Pair the remaining terms with the non-endpoint
terms in \(C_{k-2}\). By \eqref{eq:double},
\[
 C_{k-1}\ge 2M_{k-1}+M_{k-2}+2(C_{k-2}-2M_{k-2})
 =2M_k-3M_{k-2}.
\]
Adding \(M_k\) proves \eqref{eq:three}. For \(k\ge7\), using
\eqref{eq:three} at \(k-1\) and then \eqref{eq:r} gives
\(M_k\ge3M_{k-1}-3M_{k-3}\ge6M_{k-2}\). Using \eqref{eq:three}
at \(k\) now gives \eqref{eq:five}.

For \(n=m+10\) define
\[
U_m=\sum_{a=0}^{m}R_{a+7}M_{m-a},\qquad
V_m=\sum_{b=0}^{m-1}U_bM_{m-1-b}.
\]
Both sums are nonnegative by \eqref{eq:r}, so only the explicit
Motzkin terms in the remainder will need bounding. For \(d,m\ge0\),
remove the first \(d\) terms from \(C_{m+d}\).
\[
\sum_{a=0}^{m} M_{a+d}M_{m-a}
 = M_{m+d+2}-M_{m+d+1}-\sum_{a=0}^{d-1}M_a M_{m+d-a}.
\]
Applying this identity to \(U_m\) gives
\[
U_m=M_{m+9}-3M_{m+8}+2M_{m+6}
      +M_{m+5}+M_{m+4}+M_{m+3}+M_{m+2}.
\]
For \(m\ge1\), apply the same identity with \(m-1\) in place of \(m\)
to each term of \(U_b\) in the convolution defining \(V_m\).
The weighted boundary sums combine to
\(M_{m+8}-2M_{m+7}-M_{m+6}\).
Subtracting them gives
\[
V_m=M_{m+10}-4M_{m+9}+2M_{m+8}+4M_{m+7}-M_{m+2}.
\]
Adding the two forms, with \(n=m+10\), yields
\[
U_m+V_m=M_n-3M_{n-1}-M_{n-2}+4M_{n-3}
          +2M_{n-4}+M_{n-5}+M_{n-6}+M_{n-7}.
\]
Thus the closed forms in Theorem~\ref{thm:main} give
\begin{align*}
F(d_n)-F(s_n)
 &=2M_n-6M_{n-1}-M_{n-2}+8M_{n-3}-M_{n-4}\\
 &=2(U_m+V_m)+M_{n-2}-5M_{n-4}
       -2M_{n-5}-2M_{n-6}-2M_{n-7}.
\end{align*}
For \(m=0\), \(V_0=0\) as an empty sum, \(U_0=4\), and the
remainder is zero, giving the same identity. Its additive form is
checked in Lean as \nolinkurl{motzkin_remainder_identity}.

For \(n\ge13\), applying \eqref{eq:three} twice
bounds the terms after \(2(U_m+V_m)\) below by
\(4M_{n-4}-5M_{n-5}-11M_{n-6}-2M_{n-7}\).
Two applications of \eqref{eq:five} bound this below by
\(\tfrac32 M_{n-6}-2M_{n-7}\), which is at least \(M_{n-7}>0\) by
\eqref{eq:double}. The closed forms with \(M_6,\ldots,M_{12}\) equal
to \(51,127,323,835,2188,5798,15511\) give differences \(8,90,403\)
at \(n=10,11,12\).
This proves the strict comparison.

\section{Exhaustive counts}
\label{sec:census}

Each rotation orbit of preference lists on a circle with \(n+1\)
spots contains exactly one MVP parking function on the line, the
member whose final vacancy is spot \(n\). Thus the
\((n+1)^{n-1}\) lists in which the first car prefers 0 enumerate the
line parking functions once each, after rotation. This adapts Pollak's
circle argument for ordinary parking functions \cite[p.~54]{stanley}.

On the circle, use the same rule, continuing clockwise after a bump.
A vacancy is always available and exactly one remains at the end.
Rotation of the preferences rotates the final vacancy. Once it is
at \(n\), that spot was vacant throughout and was neither preferred
nor crossed during a bump. The list therefore works on the line.
Conversely, an MVP parking function on the line follows the same
steps on the circle and leaves \(n\) vacant. This proves the bijection.

\begin{table}[htbp]
\centering
\begin{tabular}{rrrr}
\toprule
\(n\) & Preference words \((n+1)^{n-1}\) & Maximum fiber size & Maximizers\\
\midrule
1  & \(1\)                 & \(1\)     & 1\\
2  & \(3\)                 & \(2\)     & 1\\
3  & \(16\)                & \(4\)     & 2\\
4  & \(125\)               & \(9\)     & 2\\
5  & \(1{,}296\)           & \(21\)    & 4\\
6  & \(16{,}807\)          & \(51\)    & 5\\
7  & \(262{,}144\)         & \(131\)   & 1\\
8  & \(4{,}782{,}969\)     & \(341\)   & 1\\
9  & \(100{,}000{,}000\)   & \(897\)   & 1\\
10 & \(2{,}357{,}947{,}691\) & \(2{,}400\) & 1\\
\bottomrule
\end{tabular}
\caption{Fiber census. The maxima for \(n\le8\) confirm
  Harris et al.~\cite[\S5, Table 1]{harris}. The maxima for
  \(n=9,10\) extend that census.}
\label{tab:census}
\end{table}

Table~\ref{tab:census} lists the maxima over all permutations. At size
6 the maximizing outcomes are \(s_6=(4,5,3,2,1,0)\),
\((5,4,3,0,2,1)\), \((5,4,3,1,0,2)\), \((5,4,3,2,0,1)\), and the
decreasing permutation \((5,4,3,2,1,0)\). The census finds \(s_n\)
uniquely maximal at sizes 7, 8 and 9. At size 10 the unique
maximizer is \(\tau=(8,9,7,5,6,4,3,2,1,0)\), with
\(F(\tau)=2{,}400\). The census and the strict comparison together
prove the maximality statement in Theorem~\ref{thm:main}.

\section{Verification and reproducibility}
\label{sec:verify}

The bundle README gives replay instructions for Lean 4.34.0 and the
census. The formal fiber counts preference lists of length \(n\) whose
forward run assigns car \(\pi(i)\) to spot \(i\), using zero-based labels
for cars and spots. In \nolinkurl{lean/MvpLargestFibre.lean},
\nolinkurl{fwdCount_eq_undoCount} equates the count by forward parking
with the count by last-car removal, as in Section~\ref{sec:rec}.
\nolinkurl{mvpFibreCard_splitRightTwoPerm} and
\nolinkurl{mvpFibreCard_doubleSwapPerm} give the two Motzkin formulas.
In \nolinkurl{lean/Challenge.lean}, \nolinkurl{split_beaten} proves
\(F(d_n)>F(s_n)\) for every \(n\ge10\).
\nolinkurl{conjecture61_false} refutes the conjecture as maximality.
\nolinkurl{counts_at_ten} gives the three size-10 fiber counts. The development uses
Lean's bundled libraries and the axioms \nolinkurl{propext},
\nolinkurl{Classical.choice}, and \nolinkurl{Quot.sound}.

The census in \nolinkurl{checks/replay_circle.cpp} computes the
global maxima in C++17 outside Lean. Run \nolinkurl{python3 checks/check.py}
from the bundle root. Independent simulation on the line reproduced all
maxima and maximizing outcomes through size 10.


\begin{thebibliography}{9}
\bibitem{harris}
P.~E. Harris, B.~M. Kamau, J.~C. Mart\'inez Mori and R.~Tian.
On the outcome map of MVP parking functions: permutations avoiding
321 and 3412, and Motzkin paths.
\emph{Enumerative Combinatorics and Applications}, 3(2), S2R11, 2023.
\href{https://doi.org/10.54550/eca2023v3s2r11}{doi:10.54550/eca2023v3s2r11}.

\bibitem{selig}
T.~Selig and H.~Zhu.
New combinatorial perspectives on MVP parking functions and their
outcome map.
\href{https://arxiv.org/abs/2309.11788v2}{arXiv:2309.11788v2}, 2023.

\bibitem{cascades}
B.~Adenbaum, N.~F. D\'iaz Morera, J.~Elder, P.~E. Harris, M.~Lynch and
J.~C. Mart\'inez Mori.
Parking cascades: from the simplest sequence to Motzkin and Catalan.
\href{https://arxiv.org/abs/2608.00735}{arXiv:2608.00735}, 2026.

\bibitem{stanley}
R.~P. Stanley and Y.~Wang. Some aspects of \((r,k)\)-parking functions.
\emph{Journal of Combinatorial Theory, Series A}, 159, 54--78, 2018.
\href{https://math.mit.edu/~rstan/papers/pf.pdf}{Author's copy}.
\end{thebibliography}
\end{document}